\documentclass{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.02in,textheight=8.86in,centering,headheight=13pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Pair Correlation and Shrinking Targets for Logarithmically Perturbed Rotations},pdfauthor={}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\cH}{\mathcal H}
\newcommand{\cI}{\mathcal I}
\newcommand{\cD}{\mathcal D}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\DeclareMathOperator{\dist}{dist}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\title{Pair Correlation and Shrinking Targets for\\ Logarithmically Perturbed Rotations}
\author{Zixuan Ye}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
For irrational $\alpha$ and $\beta>0$, we determine the pair correlation
of $n\alpha-\beta\log n$ modulo one. Let $L$ be the upper limit of
$(\log q_{i+1})/q_i$ along the continued fraction convergents
$p_i/q_i<\alpha$. For each $s>0$ the normalized number of ordered
pairs within $s/N$ has lower limit $2s$ and upper limit
$2s+4sL/\beta$, and every intermediate value is attained as a
subsequential limit. In particular, $L=0$ characterizes Poissonian pair
correlation. We locate the excess pairs near a stationary point of
the drift relative to a rational rotation. Even when $L=\infty$, for
every prescribed nonincreasing sequence of target lengths with divergent
sum, almost every translate has a number of hits asymptotic to that sum.
This strong law extends to twice continuously differentiable drifts
with $f'(x)\asymp x^{-1}$ and $-f''(x)\asymp x^{-2}$.
\end{abstract}
\tableofcontents{}

\section{Introduction}

Place the first $N$ points of a sequence on the circle $\T=\R/\Z$.
How often do two of them lie within a fixed multiple of the mean
spacing? How often does a fixed observer see a point inside a prescribed
shrinking neighborhood? For logarithmic perturbations of irrational
rotations, the same local concentration of points affects these two
questions in different ways. We give an exact formula for its effect on
the first statistic and prove that it does not change the almost sure
asymptotic in the second.

\subsection{The pair correlation criterion}

Write $\N=\{1,2,\ldots\}$ and $\|u\|=\dist(u,\Z)$. Logarithms
are natural unless a base is indicated. For a real
irrational $\alpha$ and $\beta>0$ put
\begin{equation}\label{eq:sequence}
 x_n=n\alpha-\beta\log n,\qquad
 R_N(s)=\frac1N\#\{1\le m,n\le N:\ m\ne n,\ \|x_m-x_n\|\le s/N\}.
\end{equation}
The normalization counts both orders. The sequence has \emph{Poissonian
pair correlation} if $R_N(s)\to 2s$ for each $s>0$. This is the value
predicted by independent uniform points. Uniform distribution alone
does not determine this statistic. For example, for an irrational rotation
$n\alpha$ the first $q_i$ points have minimum spacing exceeding $1/(2q_i)$
at convergent denominators $q_i$, by \eqref{eq:cf} applied to $q_{i-1},q_i$.

Yesha \cite[Theorem~1.1]{Yesha} proved Poissonian pair correlation for
$n\alpha+\beta\log n$ for every non-Liouville irrational $\alpha$ and
every nonzero real $\beta$. To describe what happens for arbitrary
irrational slopes, let $p_i/q_i$ denote the regular continued fraction
convergents of $\alpha$ and set
\begin{equation}\label{eq:L}
 L_-(\alpha)=\limsup_{\substack{i\to\infty\\p_i/q_i<\alpha}}
                 \frac{\log q_{i+1}}{q_i}\in[0,\infty].
\end{equation}

\begin{theorem}\label{thm:main}
For every irrational $\alpha$, every $\beta>0$ and each $s>0$,
\begin{equation}\label{eq:main}
 \liminf_{N\to\infty} R_N(s)=2s,\qquad
 \limsup_{N\to\infty} R_N(s)=2s+\frac{4s}{\beta}L_-(\alpha).
\end{equation}
Every finite value in this closed extended interval is a subsequential
limit. In fact $R_{q_i^2}(s)\to 2s$ for every $s>0$ along the same
sequence of squares. Thus \eqref{eq:sequence} has Poissonian pair
correlation if and only if $L_-(\alpha)=0$.
\end{theorem}

For the positive drift $n\alpha+\beta\log n$ with $\beta>0$, the
corresponding formula uses the convergents \emph{above} $\alpha$.
Indeed, reflection reduces this assertion to the theorem for $-\alpha$.
For an irrational real number, its convergents, up to a finite initial
segment, are precisely the successive strict records of
$\|q\alpha\|$ with numerator the nearest integer to $q\alpha$
(see Section~\ref{sec:tools}). Reflection preserves the denominators
and interchanges the sides.

An irrational is Liouville if for each positive integer $k$ there
are infinitely many rationals $p/q$ with $|\alpha-p/q|<q^{-k}$.
Otherwise \eqref{eq:cf} gives $q_{i+1}\ll q_i^A$ for some finite
$A$, so \eqref{eq:main} includes Yesha's range. The one-sided condition
distinguishes even between slopes with infinite irrationality exponent.
For instance, choose the next partial quotient to be
$\lceil\exp(q_i^2)\rceil$ after each upper convergent and $1$ after each
lower one. The resulting Liouville number has $L_-=0$. Reversing the
sides gives $L_-=\infty$. For any $c>0$ one can instead prescribe
$\lceil\exp(c q_i)\rceil$ after lower convergents and $1$ after upper
ones, giving $L_-=c$. These assertions follow from the denominator
recursion and the approximation bounds in \eqref{eq:cf}.

\subsection{A strong law for shrinking targets}

For $0\le u\le1$, let $J(u)$ denote either $[0,u)$ or
$[-u/2,u/2)$ on $\T$, with the same convention throughout a given
application. We use normalized Lebesgue measure on $\T$. Write
$j(n)=\lfloor\log_2 n\rfloor$. The following theorem allows the target
to be translated independently on each dyadic block.

\begin{theorem}\label{thm:target}
Let $\alpha$ be irrational. Suppose that $f$ is real valued on
$[1,\infty)$ and $C^2$ on a terminal half-line, with constants
$0<c\le C$ such that, for all sufficiently large $x$,
\begin{equation}\label{eq:f}
 \frac{c}{x}\le f'(x)\le\frac{C}{x},\qquad
 \frac{c}{x^2}\le -f''(x)\le\frac{C}{x^2}.
\end{equation}
Let $(\theta_j)_{j\ge0}$ be any fixed sequence in $\T$ and
$\psi:\N\to[0,1]$ be nonincreasing with
$\Psi(X)=\sum_{n\le X}\psi(n)\to\infty$. Then for almost every $t\in\T$,
\begin{equation}\label{eq:target}
 \sum_{n\le X}\ind_{J(\psi(n))}
      (n\alpha-f(n)+t+\theta_{j(n)})\sim\Psi(X).
\end{equation}
The assertion also holds with $+f(n)$ in place of $-f(n)$.
The exceptional null set may depend on all the prescribed data.
\end{theorem}

If $\sum_n\psi(n)<\infty$, almost every translate hits only finitely
often, by the first Borel--Cantelli lemma. Examples covered by
\eqref{eq:f} include $\beta\log x$ for $\beta>0$ and
$\log x+\lambda\sin(\log x)$ for $|\lambda|<1/\sqrt2$. In the latter
case $xf'(x)=1+\lambda\cos(\log x)$ and
$-x^2f''(x)=1+\lambda(\cos(\log x)+\sin(\log x))$.

For unperturbed rotations, Kurzweil \cite{Kurzweil} characterized the
irrationals for which every divergent monotone sequence of radii gives
infinitely many hits almost everywhere. They are exactly the badly
approximable numbers, characterized by $\inf_{q\ge1}q\|q\alpha\|>0$.
See also Fayad \cite{Fayad}. Chaika and Constantine
\cite[Theorem~1.2 of the preprint]{CC} obtained the counting asymptotic
for badly approximable rotations. In the terminology of Boshernitzan
and Chaika \cite{BC}, Theorem~\ref{thm:target} gives the Borel--Cantelli
property together with an asymptotic count. The curvature in
\eqref{eq:f} allows every irrational slope, including those for which
the upper limit in \eqref{eq:main} is infinite.

\subsection{Where the two statistics diverge}

Let $q=q_i\le\sqrt N<q_{i+1}=Q$, $p=p_i$ and $\eps=\alpha-p/q$.
At distances $d$ divisible by $q$, the rational part of the rotation
drops out. The remaining difference in \eqref{eq:sequence} is
$d\eps-\beta\log(1+d/n)$. For $d=o(n)$ a stationary point can
intervene only for $\eps>0$, near $n=\beta/\eps$. The number of
admissible $n$ for a given short distance is then of order $N/d$ when
the stationary point is well inside the observation interval and the
distance is in the range made precise below. Summing over multiples
of $q$ produces a harmonic sum. Proposition~\ref{prop:smooth}
identifies its coefficient with an absolute $o(1)$ remainder, even
when the coefficient times the harmonic sum is unbounded.

For distances comparable to $N$ we use the inverse function and the
decomposition into arithmetic progressions from Yesha
\cite[Sections 1.2 and 3--4]{Yesha}. We choose the step $q$ at the
square-root scale. When the drift along each progression becomes too
small for a derivative test, the slopes of the progressions themselves
are equidistributed modulo one. The estimates for the small initial
indices adapt the occupation counts in \cite[Section 5]{Yesha}.

For the strong law we remove a neighborhood of each stationary point.
The relative lengths removed are summable over the affected blocks.
A distinct issue remains at low Fourier frequencies that are multiples
of $q$. Pairing the two signs before estimating their sum gives a
uniform bound by a sine integral against a monotone weight. All other
frequencies admit a square-sum estimate which yields summable decay of
covariances in the separation of the dyadic scales.

\section{Continued fractions and exponential sums}\label{sec:tools}

We write $e(u)=\exp(2\pi i u)$ and use $\ll$ and $\asymp$ with
constants allowed to depend on the fixed parameters and test
functions. All sums over points of an interval are over integers
unless stated otherwise. The letters $q,Q,p,\eps$ will always be
chosen at the scale $N$ as in the introduction. In particular
$q\to\infty$, with no prescribed rate. Put $E=q\eps$. We use
\begin{equation}\label{eq:cf}
 \frac1{q(q+Q)}<|\eps|<\frac1{qQ},\qquad
 \min_{1\le h<Q}\|h\alpha\|=|E|>\frac1{2Q}.
\end{equation}
Here and below we may disregard finitely many initial indices. For
completeness, the usual recurrence for convergents gives
$q_{i+1}=a_{i+1}q_i+q_{i-1}$ and determinant $\pm1$ for consecutive
convergent vectors. Writing $\alpha$ in terms of its complete quotient
$\xi_{i+1}\in(a_{i+1},a_{i+1}+1)$ gives
$|E|=1/(q_i\xi_{i+1}+q_{i-1})$ and alternating signs of the errors.
For $0<h<Q$ express $(h,k)$ in the integral basis
$(q,p),(Q,p_{i+1})$. If the second coefficient is zero then
$|h\alpha-k|\ge|E|$. Otherwise the two coefficients are nonzero
with opposite signs, so the errors add in absolute value and
$|h\alpha-k|>|E|$. This also proves the record assertion used
above. The recurrence implies $\sum_i q_i^{-\eta}<\infty$ for
every $\eta>0$.

\begin{lemma}[Spacing]\label{lem:spacing}
Fix $0<\rho<1/4$, $D\ge1$, and let $D\le h<2D$.
Write $v_h=\|h\alpha\|$. If $D\ge\rho Q/2$, the number with
$v_h\le v$ is
\begin{equation}\label{eq:largeD}
 \ll (1+D/Q)(1+Qv)\ll_\rho D/Q+Dv \qquad (v>0).
\end{equation}
If $D<\rho Q/2$, the number with $q\nmid h$ and $v_h\le v$
is zero for $v<(1-\rho)/q$ and is $\ll_\rho(q+D)v$ otherwise.
Consequently, for every fixed $A>0$,
\begin{equation}\label{eq:ordinary}
 \#\{D\le h<2D:v_h\le AD/N,\ 
       h\notin\{kq:k\in\N,\ kq<\rho Q\}\}\ll_{\rho,A} D^2/N .
\end{equation}
\end{lemma}
\begin{proof}
In a block of $Q$ consecutive integers the points $h\alpha$ have
mutual distance at least $1/(2Q)$ by \eqref{eq:cf}. This gives
\eqref{eq:largeD}. In the second range $|h\eps|<\rho/q$.
For nonmultiples of $q$ we have $\|hp/q\|\ge1/q$, and in each block
of $q$ integers the rational points run over the full grid. Thus at
most $O((1+D/q)(1+qv))$ integers qualify, which gives the assertion
when $v\ge(1-\rho)/q$. For \eqref{eq:ordinary} the first range uses
$DQ\gg_\rho N$. In the second range a contribution requires
$D\gg_{\rho,A} N/q\ge q$.
\end{proof}

We record the exponential sum bounds to fix the uniformity needed
later. They are elementary versions of the derivative tests in
\cite{GK}. If $F'$ is monotone on an interval $I$ of
length at most $M$, $M\ge1$, and $\|F'\|\ge\lambda>0$ there, then
\begin{equation}\label{eq:first}
 \left|\sum_{n\in I} e(F(n))\right|\ll 1/\lambda .
\end{equation}
Indeed, after subtracting an integer multiple of the argument, the
successive differences $t_n=F(n+1)-F(n)$ lie monotonically in
$[\lambda,1-\lambda]$. Sum
$(e(F(n+1))-e(F(n)))/(e(t_n)-1)$ by parts and allow one endpoint.
The reciprocal factor has size and total variation $O(1/\lambda)$,
as follows from its expression in terms of $\cot(\pi t_n)$.
If instead $\lambda\le|F''|\le C_1\lambda$ with $F\in C^2(I)$,
then
\begin{equation}\label{eq:second}
 \left|\sum_{n\in I}e(F(n))\right|
 \ll_{C_1} M\sqrt\lambda+\lambda^{-1/2}.
\end{equation}
For $\lambda\ge1/16$ use the trivial bound. Otherwise separate the
part where $F'$ lies within $\sqrt\lambda$ of an integer. There
are $O_{C_1}(1+M\lambda)$ such intervals, each of length at most
$2/\sqrt\lambda$. On the complementary intervals apply \eqref{eq:first}.

\begin{lemma}\label{lem:higher}
Suppose $\sqrt N\le L\le N$, $k\ge3$ is fixed and $F\in C^k(I)$
on an interval of length $O(L)$ with $|F^{(k)}|\asymp N/L^k$.
Then $\sum_{n\in I'}e(F(n))=o(L)$ uniformly in subintervals
$I'\subset I$ and in the phases with the stated bounds.
\end{lemma}
\begin{proof}
Let $r=k-2$ and $H=\lfloor L N^{-1/(4r)}\rfloor$. For a sequence
$z_n$ bounded by one and supported on $O(L)$ consecutive integers,
Cauchy--Schwarz applied to $\sum_n\sum_{h=1}^H z_{n+h}$ gives
\[
 \frac{|\sum_n z_n|^2}{L^2}
 \ll H^{-1}+\frac1H\sum_{h=1}^H\frac{|\sum_n z_{n+h}\overline{z_n}|}{L}.
\]
Iterating, with Cauchy--Schwarz on each average, bounds the
$2^r$-th power of the normalized sum by $O_r(H^{-1})$ plus a
constant times the mean normalized absolute sum for the $r$-fold
differences over $1\le h_1,\ldots,h_r\le H$. The common interval
of summation is the intersection of the translates of $I'$.
The proportion with some $h_i<HN^{-1/(8r)}$ is $o(1)$. For the
others the second derivative of the differenced phase has size
comparable to $\lambda=(N/L^k)\prod_i h_i$, by repeated integration
of the constant-sign $k$-th derivative. Now
$N^{5/8}\ll\lambda L^2\ll N^{3/4}$ and $\lambda\ll N^{-1/4}$.
Equation \eqref{eq:second} gives $o(L)$ as required.
\end{proof}

\section{A local formula for pair counts}\label{sec:local}

We first keep both the initial position and the separation of the
indices. This reveals which pairs can contribute an excess at scale
$1/N$. Use $x_n$ from \eqref{eq:sequence} and set
\[
 X_N=\frac{\beta}{N\eps},\qquad
 V(u)=\frac1{\exp(u/\beta)-1}\quad(u>0).
\]
Extend test functions of the first coordinate by zero to the
nonpositive half-line.

\begin{proposition}\label{prop:smooth}
For $W\in C_c^\infty((0,\infty)\times\R)$ and
$g\in C_c^\infty(\R)$, put
\[
 \mathcal P_N(W,g)=\frac1N\sum_{n,d\ge1}\ \sum_{m\in\Z}
 W(n/N,d/N)\,g\big(N(x_{n+d}-x_n-m)\big).
\]
Then, for every irrational $\alpha$,
\begin{equation}\label{eq:local}
 \mathcal P_N(W,g)=
 \left(\int_0^\infty\!\int_0^\infty W(x,y)\dd x\dd y+
 \frac{X_N^2}{\beta}\,W(X_N,0)\frac{\log N}{q}\right)
 \int_{\R}g(z)\dd z+o(1).
\end{equation}
The error tends to zero in absolute value even if the second term is
unbounded.
\end{proposition}

\subsection{Separations comparable to the sample size}\label{sec:long}

We first prove the proposition when $W$ vanishes near $y=0$. We may
keep just its restriction to $y>0$. Put $u=d\alpha-m$, $y=d/N$.
On the support of the summand, both $u$ and $y$ belong to compact
subintervals of $(0,\infty)$ for all large $N$. Indeed,
$u=\beta\log(1+d/n)+O(1/N)$ there. Apply Poisson summation in $n$,
extending the smooth summand by zero to the left of its support.
Equivalently, periodize in $n$ and evaluate the absolutely convergent
Fourier series at zero. With $z=N(u-\beta\log(1+d/n))$ we have
$n=dV(u-z/N)$. After a possible change of sign of the Fourier
index, the term of order $\ell$ is
\begin{equation}\label{eq:poisson}
 \frac1N\sum_{d\ge1,\,m\in\Z} b_{\ell,N}(y,u)\,e\big(\ell dV(u)\big),
\end{equation}
where
\begin{align*}
 b_{\ell,N}(y,u)
 &=\int_{\R} -yV'(u-z/N)\, W\big(yV(u-z/N),y\big)g(z)\\
 &\hspace{32mm}{}\cdot e\big(\ell Ny[V(u-z/N)-V(u)]\big)\dd z .
\end{align*}
We may insert smooth cutoffs on a fixed positive rectangle in $(y,u)$
which are one on the relevant support. For fixed $\ell$ the amplitudes
have uniformly bounded derivatives of every fixed order. In the
exponent the derivative of $Ny[V(u-z/N)-V(u)]$ with respect to $z$
is $-yV'(u-z/N)$, bounded away from zero. Thus repeated integration
by parts gives $b_{\ell,N}\ll_A (1+|\ell|)^{-A}$ for every $A>0$.
There are $O(N)$ pairs $(d,m)$ in the rectangle, so it suffices to
take limits for individual $\ell$.

For $\ell=0$ the amplitude converges uniformly to
$-yV'(u)W(yV(u),y)\int g$. Periodize in $u$. For a continuous
function $B(y,v)$ compactly supported in $y>0$ and periodic in $v$,
\[
 \frac1N\sum_{d\ge1}B(d/N,d\alpha)\longrightarrow
 \int_0^\infty\!\int_{\T}B(y,v)\dd v\dd y .
\]
This follows by approximation by trigonometric polynomials in $v$
and step functions in $y$, using the geometric sum for each nonzero
frequency. Unfolding the periodization and putting $x=yV(u)$ gives
the first term of \eqref{eq:local}.

Fix $\ell\ne0$. Following the progression method of \cite{Yesha},
write uniquely
\[
 d=r+qk,\qquad m=s_0+pk,\qquad
 0\le r<q,\qquad r,s_0,k\in\Z .
\]
Let
\begin{equation}\label{eq:length}
 L=\min(N/q,1/|E|),\qquad a=qL/N,\qquad b=EL .
\end{equation}
Then $L\ge\sqrt N$ and $\max(a,|b|)=1$. At fixed $r,s_0$ the
successive changes of $(y,u)$ are $(q/N,E)$. The intersection with
the support rectangle lies in an interval of length $O(L)$ in $k$.
For each $r$ there are $O(1+N|E|/q)$ possible integers $s_0$, since
$u=r\alpha-s_0+kE$ and $k$ ranges over $O(N/q)$ consecutive
integers. Thus there are $O(N/L)$ rows. The amplitude on each row
has bounded total variation. At a reference point $(y_0,u_0)$
in the rectangle with parameter $k_0$, put $w=(k-k_0)/L$. The phase is
\[
 N\ell(y_0+aw)V(u_0+bw).
\]
We treat three cases, passing to a further subsequence of any given
subsequence as necessary.

\paragraph{Case 1. The quantity $|b|$ is bounded below.}
There are a fixed $K\ge3$ and a constant $\eta>0$ such that at every
admissible $(y,u,a,b)$ at least one derivative of order $3$ through
$K$ of $(y+at)V(u+bt)$ at $t=0$ has absolute value at least $\eta$.
Otherwise a compactness argument gives a limiting function all of
whose derivatives of order at least three vanish at zero. Analyticity
would give a polynomial $P$ of degree at most two satisfying
\[
 P(t)\big(\exp((u+bt)/\beta)-1\big)=y+at .
\]
This identity would hold for all real $t$ by analytic continuation.
Exponential growth in one direction forces $P=0$, contrary to $y>0$.
The derivative bounds on a slightly larger rectangle allow each row
to be subdivided into a bounded number of intervals, on each of which
one such derivative stays bounded away from zero. In the integer
variable its size, including the factor $N\ell$, is comparable to
$N/L^\nu$ for some derivative order $3\le\nu\le K$.
Lemma~\ref{lem:higher} and partial summation give $o(L)$ uniformly
per row, as required.

\paragraph{Case 2. We have $b\to0$ and $N|b|\to\infty$.}
Now $a=1$. The second derivative in $w$ after removal of $N\ell$
is $2bV'(u)+b^2 yV''(u)$, of size comparable to $|b|$.
By \eqref{eq:second} the sum on any part of a row, divided by $L$,
is bounded by a constant times
\[
 \frac{\sqrt{N|b|}}L+\frac1{\sqrt{N|b|}}=o(1).
\]
Partial summation and the row count again suffice.

\paragraph{Case 3. We have $N|b|=O(1)$.}
Here $a=1$, $L=N/q$ and $b=N\eps$. Put $t=rp/q-s_0$, so
$u=t+d\eps$ and $|d\eps|\ll1/N$. The factor
$e(\ell d[V(u)-V(t)])$ has bounded variation along a row. Indeed,
the derivative of $d[V(t+d\eps)-V(t)]$ with respect to $d$ is
$O(N|\eps|)=O(1/N)$. Absorb this factor in the amplitude.
The remaining linear phase has increment $\ell qV(t)$. Distinct
rows give distinct $t=j/q$, by coprimality. All these $t$ lie
in a fixed compact interval $I\subset(0,\infty)$. The absolute
value of \eqref{eq:poisson} is therefore
\[
 \ll\frac1q\sum_{j/q\in I}
       \min\left(1,\frac1{L\|\ell qV(j/q)\|}\right),
\]
where a term with zero denominator is one. For any fixed nonzero
integer $h$, the second derivative of $h\ell q V(j/q)$ in $j$ has
size comparable to $1/q$, since $V''$ is positive on $I$.
Equation \eqref{eq:second} bounds the corresponding sum by $O(\sqrt q)$.
By the Fourier criterion for uniform distribution, the number
with $\|\ell qV(j/q)\|<\delta$ is at most $O_I(\delta q)+o(q)$
for fixed $0<\delta<1/2$. The remaining terms contribute
$O_I(1/(L\delta))$ after division by $q$. Let $N\to\infty$ and then
$\delta\downarrow0$. This proves the desired cancellation even in the
absence of a power lower bound on $q$ in terms of $N$.

\subsection{Short separations and the exceptional term}\label{sec:short}

Fix $\rho=1/8$ and a small constant $\gamma>0$. Choose a smooth
function $0\le\chi\le1$ equal to one on $[0,1]$ and zero on
$[2,\infty)$. Split the weight using $\chi(y/\gamma)$ and
$1-\chi(y/\gamma)$ for $y\ge0$. The latter part can be extended by
zero to $y<0$ and was evaluated in Section~\ref{sec:long}. We bound
the former, keeping constants independent of sufficiently small
$\gamma$ unless a dependence is indicated.

For $D\le d<2D$ with $d\le 2\gamma N$, where $D$ runs over powers
of two, a nonzero summand requires $n\asymp N$ and
$\|d\alpha\|\ll D/N$. For fixed $d$, only boundedly many $m$ are
possible. The derivative with respect to $n$ of the unscaled
difference is $\beta d/(n(n+d))\asymp D/N^2$. Hence there are
$O(N/D)$ admissible pairs $(n,m)$ per $d$. By
Lemma~\ref{lem:spacing}, after excluding
\begin{equation}\label{eq:exceptional}
 q\mid d,\qquad 1\le d<\rho Q ,
\end{equation}
the normalized contribution is $O(D/N)$ per dyadic range and
$O(\gamma)$ in total.

For \eqref{eq:exceptional} we have $|d\eps|<\rho/q$, so for small
enough $\gamma$ the only possible $m$ is $dp/q$. The condition
\begin{equation}\label{eq:balance}
 d\eps=\beta\log(1+d/n)+O(1/N)
\end{equation}
then forces $\eps>0$ and $N\eps\asymp1$, since $d\ge q\to\infty$.
Fix a compact interval in $(0,\infty)$ containing every possible
$X_N$ from this argument as well as the support of $W(\cdot,0)$.
Outside it both the exceptional contribution and the additional
term in \eqref{eq:local} vanish. Inside it \eqref{eq:cf} implies
\begin{equation}\label{eq:critical}
 N\asymp qQ,\qquad Q\asymp N/q .
\end{equation}
In particular the cutoff $d<\rho Q$ restricts all these distances to
$o(N)$.

For each such $d$, put $z=N(d\eps-\beta\log(1+d/n))$.
On the fixed support of $g$, $d\eps-z/N$ is positive for large $N$.
The inverse $n=dV(d\eps-z/N)$ and $V(u)=\beta/u+O(1)$ at $0^+$
give, uniformly there,
\begin{equation}\label{eq:root}
 \frac nN=X_N+O(d/N+1/d),\qquad
 \frac{\mathrm dn}{\mathrm dz}
 =\frac{n(n+d)}{N\beta d}
 =\frac Nd\left(\frac{X_N^2}{\beta}+O(d/N+1/d)\right).
\end{equation}
Replacing the $n$-sum by its integral costs $O(1)$ before normalization.
Indeed, the error is bounded by the total variation of the integrand,
and the variation of $g(z(n))$ is bounded by that of $g$ by monotonicity.
The other factor has bounded supremum and variation as well. Thus the
contribution of this $d$ to the normalized sum is
\[
 \chi(d/(\gamma N))\frac{X_N^2W(X_N,0)}{\beta d}\int_{\R}g(z)\dd z
 +O(1/N+1/d^2).
\]
The errors sum to $O(1/q)$, by $Q\ll N/q$ and $q\mid d$. Writing
$\log^+ t=\max(0,\log t)$ and $B=\min(\gamma N,\rho Q)$, we have
\begin{align}
 \sum_{\substack{q\mid d\\1\le d<\rho Q}}\frac{\chi(d/(\gamma N))}{d}
 &=\frac{\log^+(B/q)+O(1)}q
 =\frac{\log N}{q}+O_\gamma\left(\frac{1+\log q}{q}\right).
 \label{eq:harmonic}
\end{align}
The first equality follows by summing up to $B$ and bounding the
transition from $B$ to $2B$. For the second, $B/q\asymp_\gamma N/q^2$
and $N\ge q^2$. In particular the absolute error tends to zero
regardless of the size of $\log N/q$.
The omitted ordinary integral on $0<y\le2\gamma$ is $O(\gamma)$.
The difference in \eqref{eq:local} is now $O(\gamma)+o_\gamma(1)$.
Letting $\gamma\downarrow0$ completes the proof of
Proposition~\ref{prop:smooth}.

\section{The full range of pair correlation}\label{sec:limits}

We pass from smooth weights to the sharp cutoff in \eqref{eq:sequence}.
For fixed $s>0$ and $N>2s$, each qualifying pair with ordered
indices $n<n+d$ determines exactly one integer in the definition of
$\mathcal P_N$. We multiply the count for $d>0$ by two.

\subsection{Lower bounds and the location of the peaks}

Use smooth minorants between zero and one of the indicator of
\[
 \{(x,y):x>0,\ y>0,\ x+y\le1\}
\]
supported away from both axes, and smooth minorants of
$\ind_{[-s,s]}$. Approaching the area $1/2$ and length $2s$
from below in \eqref{eq:local} gives $\liminf_N R_N(s)\ge2s$.

Suppose $L_-(\alpha)>0$. Choose lower convergents with
$(\log Q)/q\to L_-(\alpha)$ and fix $0<u<1$. Take $N$ to be
the nearest integer to $\beta/(u\eps)$. Then $N\asymp_u qQ$,
$Q/q\to\infty$, and hence $q\le\sqrt N<Q$ for all sufficiently
large terms of this subsequence. Moreover $X_N\to u$ and
$(\log N)/q=(\log Q)/q+o(1)$. Choose now $0\le W\le1$ equal
to one in a neighborhood of $(u,0)$, with its restriction to
$y\ge0$ supported in $x>0,\ x+y<1$. Its integral over the positive
quadrant can approach $1/2$. In particular one may smooth across
$y=0$ without losing the value at $(u,0)$, since only $d>0$
is counted. Thus
\[
 \limsup_N R_N(s)\ge 2s+\frac{4s u^2}{\beta}L_-(\alpha).
\]
When $L_-(\alpha)=\infty$ a single choice of $W$ and a nonzero
nonnegative minorant of $\ind_{[-s,s]}$ already gives divergence
along the subsequence. Taking $u\uparrow1$ gives the desired lower
bound for the upper limit.

\subsection{Small indices and the upper bounds}

Fix $0<\delta<1$. Restrict first to pairs with both indices at
least $\delta N$. Smoothly majorize the triangle $x\ge\delta$,
$y\ge0$, $x+y\le1$ on the half-plane $y\ge0$ by weights
$0\le W\le1$ supported in $\delta/2\le x\le1+\eta$, with
arbitrarily small excess area there. Majorize $\ind_{[-s,s]}$
likewise with arbitrarily small excess integral. These approximations,
and the minorants above, follow by taking slightly enlarged or reduced
regions and convolving with nonnegative smooth kernels of smaller
support. All their boundaries have measure zero.
If $L_-(\alpha)<\infty$ and the exceptional term is present, then
$\eps>0$ and \eqref{eq:critical} holds with constants depending on
the fixed support. Consequently $(\log N)/q\le L_-(\alpha)+o(1)$
and $X_N\le1+\eta$. Letting the excess integrals and then $\eta$
tend to zero gives for the restricted statistic the upper limit bound
\begin{equation}\label{eq:truncated}
 2s(1-\delta)^2+\frac{4s}{\beta}L_-(\alpha).
\end{equation}
On $N=q_i^2$ the same argument gives just $2s(1-\delta)^2$ for
\emph{every} irrational $\alpha$, since $(\log N)/q_i=o(1)$.

We justify the removal of the cutoff, including the case of
unbounded peaks at earlier scales. At a dyadic scale $M\le N$, choose
$q_M\le\sqrt M<Q_M$ to be the corresponding consecutive denominators.
An upper bound from \eqref{eq:local}, with fixed nonnegative smooth
majorants for $1\le x\le2$, $0\le y\le1$ and $|z|\le2$, gives
\begin{equation}\label{eq:occupation}
 \#\{M\le m,n<2M:\|x_m-x_n\|\le2/M\}
 \ll M+\ind_{\mathcal A_M}\frac{M\log(2M)}{q_M}.
\end{equation}
Here $\mathcal A_M$ means that the convergent with denominator $q_M$
is below $\alpha$ and $c_1q_M Q_M\le M\le C_1 q_M Q_M$ for fixed
positive constants from the support. We included the diagonal and
enlarged the constant for finitely many small $M$. If $L_-<\infty$,
the right side is $O_\alpha(M)$, with dependence on $\beta$ understood.

Partition $\T$ into $N$ equal half-open arcs and let $v(S)$ record
the number of points in each arc with index in $S$. For any
$S\subset[M,2M)$, the square of its Euclidean norm is bounded
by \eqref{eq:occupation}, since points in one cell are within $1/N$.
When $L_-<\infty$, summing the resulting norm bounds over dyadic
scales gives
\begin{equation}\label{eq:initial}
 \norm{v([1,\delta N])}_2\ll\sqrt{\delta N},\qquad
 \norm{v([1,N])}_2\ll\sqrt N .
\end{equation}
For $N=R^2$ with $R=q_i$ and $M<N$ we have $Q_M\le R$.
The extra term in \eqref{eq:occupation} is then $O(R\log(2N))$
whenever present. If $M=N$, the same estimate follows from $q_M=R$.
Thus \eqref{eq:initial} holds on these squares without any condition
on $L_-$, with an additive
$O(\sqrt R(\log(2N))^{3/2})=o(\sqrt N)$ in each estimate.

A pair within $s/N$ can only use cells whose circular indices
differ by at most $\lceil s\rceil+1$. Applying Cauchy--Schwarz to
each such shift of the two vectors in \eqref{eq:initial}, we find
that all pairs with at least one small index contribute
$O_s(\sqrt\delta)+o(1)$ after division by $N$. Taking
$\delta\downarrow0$ in \eqref{eq:truncated} and its version for
squares proves both bounds in \eqref{eq:main} and the assertion
about $q_i^2$.

\subsection{Intermediate values}

The sequence $x_n$ is uniformly distributed modulo one. Indeed, for
each fixed $h\in\Z\setminus\{0\}$, partial summation with the
bounded geometric sums of $e(hn\alpha)$ and the weight
$n^{-2\pi i h\beta}$ gives $\sum_{n\le N}e(hx_n)=O_{h,\alpha,\beta}
(\log(2N))$. The Fourier criterion follows by uniform trigonometric
approximation of continuous functions and approximation of intervals
from above and below. In particular the number of the first $N$
points in any arc of length $2s/N$ is $o(N)$, uniformly in its
center. To see uniformity, cover by at most two adjacent cells of
a fixed sufficiently fine mesh and then let the mesh size decrease.

In passing from $N$ to $N+1$ the distance threshold decreases and
the old pairs receive smaller weight. A positive increment is
therefore bounded by twice the number of points close to the new
point divided by $N+1$. This gives $R_{N+1}(s)\le R_N(s)+o(1)$.
Every finite level strictly between the two extreme limits is
crossed upwards infinitely often, with overshoot tending to zero.
This proves the remaining assertion of Theorem~\ref{thm:main}.

\section{Removing stationary points and estimating the spectrum}\label{sec:fourier}

From now on put $y_n=n\alpha-f(n)$, where $f$ satisfies \eqref{eq:f}.
No condition on $L_-(\alpha)$ is imposed. On a block
$\cD_N=[N,2N)\cap\N$, $N=2^j$, choose $q,Q,p,\eps$ at scale $N$
as before. We work with sufficiently large blocks. Set
$\delta_N=q^{-1/2}$. If the equation
\begin{equation}\label{eq:T}
 f'(T)=\eps
\end{equation}
has a solution in $[N/2,3N]$, remove all $n\in\cD_N$ with
$|n-T|\le\delta_N N$. Otherwise remove nothing. Denote the retained
set by $\cI_N$ and the deleted proportion by $r_N$.
The solution, when present, is unique. The same convergent can
trigger a deletion for only a bounded number of dyadic blocks,
since it fixes $T$. Hence
\begin{equation}\label{eq:remove}
 \sum_{N=2^j}r_N<\infty ,
\end{equation}
by $r_N\le 2\delta_N+1/N$ on affected blocks and
$\sum_i q_i^{-1/2}<\infty$. We can omit any finite initial
collection of blocks in sums of this kind.

\subsection{Pair counts on the retained set}

\begin{lemma}\label{lem:retained}
For every fixed $A>0$,
\[
 \#\{m,n\in\cI_N:\|y_m-y_n\|\le A/N\}\ll_A N .
\]
\end{lemma}
\begin{proof}
Include the diagonal trivially and take $m=n+d$, $d>0$. The
derivative in $n$ of $d\alpha-f(n+d)+f(n)$ is comparable to
$d/N^2$, by \eqref{eq:f}. Its variation in value over the allowed
range is $O(1)$, so each $d$ permits $O_A(N/d)$ choices for $n$.
This suffices when $d\ge\gamma N$ for fixed small $\gamma>0$.
For smaller $d$ in $[D,2D)$ we need $\|d\alpha\|\ll_A D/N$,
so \eqref{eq:ordinary} bounds the contribution outside
\eqref{eq:exceptional} by $O_A(D)$ per dyadic range.

In \eqref{eq:exceptional}, the nearest integer to the difference must
be $dp/q$ for small enough $\gamma$, since $|d\eps|<\rho/q$ and
$|f(n+d)-f(n)|\ll d/N$. At some $\tau\in[n,n+d]$ the mean value
theorem gives
\[
 |\eps-f'(\tau)|\le A/(Nd).
\]
Since $d\ge q\to\infty$ and $\tau\in[N,2N]$, the bounds on $-f''$
show that $\eps$ lies between $f'(3N)$ and $f'(N/2)$. Indeed the
two outer gaps in derivative values are each $\gg1/N$. Thus
\eqref{eq:T} holds and $|T-\tau|\ll_A N/d$. Moreover
$\eps\asymp1/N$, so $Q\asymp N/q$ by \eqref{eq:cf}. It follows that
\[
 |n-T|\le d+O_A(N/d)\ll_A N/q<\delta_N N
\]
for large $N$, contradicting retention. Summing the ordinary
contributions proves the lemma.
\end{proof}

\subsection{A decomposition of the exponential sums}

For any interval of indices $I\subset\cD_N$, put
\[
 S_N(h;I)=\frac1N\sum_{n\in I\cap\cI_N}e(h y_n)\qquad(h\in\Z).
\]
Choose a fixed $0<\rho<1/8$ sufficiently small in terms of $C$
in \eqref{eq:f}, in particular $\rho(1+2C)<1/2$. Define
\begin{equation}\label{eq:resonances}
 \cH_N=\{h\in\Z:0<|h|\le\rho\min(Q,N),\ q\mid h\},\qquad
 U_N(h;I)=
 \begin{cases}
  S_N(h;I),& h\notin\cH_N\cup\{0\},\\
  0,&\text{otherwise}.
 \end{cases}
\end{equation}

\begin{proposition}\label{prop:spectrum}
Uniformly over all such intervals $I$ and all real $H\ge1$,
\begin{align}
 \sum_{|h|\le H}|U_N(h;I)|^2&\ll H/N,\label{eq:energy}\\
 \sup_{t\in\T}\left|\sum_{h\in\cH_N} S_N(h;I)e(ht)\right|
   &\ll q^{-1/2}.\label{eq:uniform}
\end{align}
\end{proposition}

\begin{proof}[Proof of \eqref{eq:energy}]
We suppress $I$ below. First take $H\ge N$. For
$K=\lceil2H+2\rceil$, the Fej\'er kernel
\[
 F_K(u)=\frac1K\left|\sum_{r=0}^{K-1}e(ru)\right|^2
   =\sum_{|h|<K}(1-|h|/K)e(hu)
   \ll H(1+H\|u\|)^{-2}
\]
has coefficients at least $1/2$ on $|h|\le H$. Therefore
\[
 N^2\sum_{|h|\le H}|S_N(h)|^2
 \le 2\sum_{m,n\in I\cap\cI_N}F_K(y_m-y_n).
\]
Divide the circle into $\lceil H\rceil$ equal cells. The sum of the
squared occupation numbers is $O(N)$ by Lemma~\ref{lem:retained}
with $A=1$. For each circular displacement of the cells the sum of
the products of occupation numbers is also $O(N)$ by
Cauchy--Schwarz. For circular displacement of absolute value $l$,
$F_K\ll H(1+l)^{-2}$, since points in the two cells are at
distance at least $(l-1)/\lceil H\rceil$ for $l\ge1$. Summation gives
$O(HN)$ on the right.

For $H\le N$ it suffices to consider positive frequencies, by
conjugation. On $D\le h<2D$, $h\le H$, put $v_h=\|h\alpha\|$.
As $I\cap\cI_N$ consists of at most two intervals,
\eqref{eq:second} gives
\begin{equation}\label{eq:lowfreq}
 |S_N(h)|\ll D^{-1/2},\qquad
 |S_N(h)|\ll (Nv_h)^{-1}\quad\text{if }v_h\ge C_0D/N .
\end{equation}
Indeed the second derivative has size $\asymp D/N^2$ and $D\le N$.
The other bound follows from \eqref{eq:first} with $C_0$ large
enough to make $|hf'(x)|\le v_h/2$ throughout the block.

We claim that the sum of squares over the remaining frequencies in
this dyadic range is $O(D/N)$. For $D\ge\rho N/2$ the first bound
suffices. Otherwise, when $D\ge\rho Q/2$, \eqref{eq:largeD} gives
$O_\rho(D^2/N)$ frequencies with $v_h\le C_0D/N$ and
$O_\rho(Dv)$ with $v<v_h\le 2v$ for $v\ge C_0D/N$, using
$DQ\gg_\rho N$. The former contribute $O(D/N)$, and the latter,
summed over dyadic $v$ from $C_0D/N$, contribute
$O(D N^{-2}(N/D))=O(1/N)$.

It remains to consider $D<\rho\min(Q,N)/2$. Each remaining
frequency is a nonmultiple of $q$. Lemma~\ref{lem:spacing}
again gives the required near count. Away from zero we have
$O_\rho((q+D)v)$ frequencies in the same bands, with $v\gg1/q$
for nonempty bands. Their contribution is
$O((q+D)q/N^2)=O(D/N)$ since $q^2\le N$ and $D\ge1$.
Summing in $D$ proves \eqref{eq:energy}.
\end{proof}

\begin{lemma}\label{lem:euler}
Let $A,B$ be half-integers in $\Z+1/2$, $A<B$, and let
$\phi\in C^2[A,B]$ have monotone derivative with $|\phi'|\le1/2$.
Then
\[
 \sum_{A<n<B}e(\phi(n))=\int_A^B e(\phi(x))\dd x+O(1)
\]
with an absolute constant.
\end{lemma}
\begin{proof}
Integrating by parts between the integers with the sawtooth
$\{x\}-1/2$ expresses the difference as its integral against
$2\pi i\phi'(x)e(\phi(x))$. The endpoint terms vanish. Replace
the sawtooth by its Fej\'er means, bounded uniformly and converging
almost everywhere. For nonzero integer $k$ the coefficient is
$O(1/|k|)$, and
\[
 \int_A^B \phi'(x)e(kx+\phi(x))\dd x=O(1/|k|).
\]
Indeed $\phi'/(k+\phi')$ is monotone of size $O(1/|k|)$, so
integration by parts against the derivative of the exponential
gives the stated bound. The resulting majorant is summable.
\end{proof}

\begin{proof}[Proof of \eqref{eq:uniform}]
For $h\in\cH_N$ one may subtract $hp n/q$ from the phase at the
integer points. Put $F(x)=\eps x-f(x)$. On each interval of retained
consecutive integers in $I$, extend the two endpoints outwards by
$1/2$ to form $[A,B]$. We have $|(hF)'|\le \rho(1+2C)<1/2$
by \eqref{eq:cf}, and the derivative is monotone. By
Lemma~\ref{lem:euler}, replacing the sums by integrals in the left
side of \eqref{eq:uniform} costs
$O(\#\cH_N/N)=O(1/q)$ uniformly in $t$.

On every extended interval we have
\begin{equation}\label{eq:derivative-gap}
 |F'(x)|\gg\delta_N/N .
\end{equation}
If \eqref{eq:T} has a solution in $[N/2,3N]$, use the distance at
least $\delta_N N-1/2$ from that solution and integrate $-f''$.
Otherwise the gap is $\gg1/N$ by comparison with the two outer
derivative values. Thus $F$ is monotone on $[A,B]$. With $u=F(x)$
and $J=F([A,B])$, the normalized integral sum for that interval is
\[
 \int_J w(u)\sum_{1\le |l|\le L_0}e(lq(u+t))\dd u,\quad
 w(u)=\frac1{N|F'(F^{-1}(u))|},\quad
 L_0=\left\lfloor\frac{\rho\min(Q,N)}q\right\rfloor .
\]
The weight is monotone and bounded by $O(1/\delta_N)$.
A primitive of the trigonometric sum in this display is
\[
 \frac1{\pi q}\sum_{l=1}^{L_0}\frac{\sin(2\pi l q(u+t))}{l}.
\]
To see the uniform $O(1/q)$ bound, put $v=q(u+t)$. When
$v\notin\Z$, the terms with $l\le1/\|v\|$ have bounded total by
$|\sin(2\pi l v)|\le2\pi l\|v\|$, and partial summation with
the geometric sum gives the same bound for the remaining terms.
For $v\in\Z$ all terms vanish. Integration by parts thus gives
$O(1/(q\delta_N))=O(q^{-1/2})$. The pairing of signs is what
keeps this bound independent of $\log L_0$.
\end{proof}

\section{From dyadic counts to a strong law}\label{sec:law}

We first establish an estimate for one fixed arc per block. Allowing
arbitrary lengths at this stage will let us use the estimate on
subintervals and include very sparse selections of scales.

\subsection{One arc per block}

\begin{proposition}\label{prop:block}
Fix $1\le a<b\le2$. For each $j\ge0$ put $N=2^j$, choose an arc
$B_j\subset\T$ of length $b_j/N$ with $0\le b_j\le N$, and let
$I_j=[aN,bN)\cap\N$. Put $B(J)=\sum_{0\le j<J} b_j$. If $B(J)\to
\infty$, then for almost every $t$,
\begin{equation}\label{eq:block}
 \sum_{j<J}\sum_{n\in I_j}\ind_{B_j}(y_n+t)
    =(b-a)B(J)+o(B(J)).
\end{equation}
If $\sum_j b_j<\infty$, almost every $t$ has only finitely many hits.
\end{proposition}

\begin{proof}
The expectation on block $j$ is $(b-a+O(1/N))b_j$. This proves
the convergence assertion and gives the claimed main term after
summation in the divergent case, since
$\sum_{j<J}b_j/2^j=o(B(J))$ then. We assume divergence below.

\paragraph{Fourier decomposition.}
For every sufficiently large $N=2^j$ let
\[
 Z_N(t)=\sum_{n\in I_j\cap\cI_N}
       \left(\ind_{B_j}(y_n+t)-\frac{b_j}{N}\right).
\]
Write $\widehat Z_N(h)=\int_{\T} Z_N(t)e(-ht)\dd t$.
For $h\ne0$ we have
\[
 \widehat Z_N(h)=N S_N(h;I_j)\int_{B_j}e(-hv)\dd v.
\]
Let $P_N$ be the sum of its Fourier modes in $\cH_N$ and
$Y_N=Z_N-P_N$. For the finitely many initial blocks we may set
these functions to zero, accounting for the original counts by
a bounded error. By integrating \eqref{eq:uniform} with the
argument $t-v$ over $v\in B_j$ and multiplying by $N$ we obtain
\begin{equation}\label{eq:supP}
 \|P_N\|_\infty\ll b_j q^{-1/2}.
\end{equation}
The remaining Fourier coefficients have absolute value at most
$\min(b_j,N/|h|)|U_N(h;I_j)|$ for $h\ne0$. Consequently, for
every real $H\ge1$,
\begin{equation}\label{eq:cut}
 \sum_{|h|\le H}|\widehat Y_N(h)|^2\ll b_j^2 H/N,\qquad
 \sum_{|h|>H}|\widehat Y_N(h)|^2\ll N/H .
\end{equation}
The first estimate is \eqref{eq:energy}, and for the second we use
the same bound on $2^k H<|h|\le2^{k+1}H$ and sum over $k\ge0$.
Choosing $H=N/b_j$ gives $\|Y_N\|_2^2\ll b_j$ by Parseval if
$b_j>0$. When $b_j=0$ the function vanishes almost everywhere.

\paragraph{Across different scales.}
For $M=2^i<N=2^j$ with $b_i b_j>0$, split the inner product at
$H=\sqrt{MN}/b_i\ge1$. By Cauchy--Schwarz and \eqref{eq:cut},
\begin{align}
 |\langle Y_M,Y_N\rangle|
 &\ll \sqrt{b_i}\,b_j\sqrt{H/N}+\sqrt{M/H}\sqrt{b_j}\notag\\
 &=\left(b_j+\sqrt{b_i b_j}\right)(M/N)^{1/4}
 \ll(b_i+b_j)2^{-(j-i)/4} .\label{eq:cov}
\end{align}
The first term uses the low frequencies of $Y_N$, the second
the high frequencies of $Y_M$. The availability of both estimates
for $H<N$ as well as $H\ge N$ allows $b_i$ to grow. Summing
\eqref{eq:cov} and including the diagonal gives
\begin{equation}\label{eq:variance}
 \int_{\T}\left|\sum_{j<J}Y_{2^j}(t)\right|^2\dd t\ll B(J).
\end{equation}

\paragraph{Restoring the omitted terms.}
Since $q=q(2^j)\to\infty$, \eqref{eq:supP} gives
$\sum_{j<J}\|P_{2^j}\|_\infty=o(B(J))$.
Let $D_j(t)$ denote the nonnegative count on $I_j\setminus\cI_N$.
Then $\E D_j\le b_j r_N$ and \eqref{eq:remove} yields
\[
 \sum_j\frac{\E D_j}{1+B(j+1)}<\infty .
\]
By nonnegativity the corresponding series with $D_j(t)$ in place
of $\E D_j$ is finite almost everywhere. For such $t$,
$\sum_{j<J}D_j(t)=o(B(J))$. Indeed, after a fixed initial part,
the tail up to $J$ is bounded by $1+B(J)$ times the tail of the
convergent series. The same argument applies to the expectations.

\paragraph{Almost sure convergence.}
For each $k\ge1$ take the first and last indices $J$ in the group
$k^2\le B(J)<(k+1)^2$ if it is nonempty. Each group is finite by
divergence. For these at most two indices the probability that the
absolute value of the sum in \eqref{eq:variance} exceeds
$\eta B(J)$ is $O(1/(\eta^2 k^2))$ for any fixed $\eta>0$.
The first Borel--Cantelli lemma, applied for $\eta=1/l$ with
$l\in\N$, yields an $o(B(J))$ error almost everywhere at these
indices. Restoring the omitted terms proves \eqref{eq:block}
there. The original count is nondecreasing in $J$, and the ratio
of the extreme values of $B(J)$ in each group tends to one.
Squeezing within each nonempty group proves the assertion for all
$J$, including when a large $b_j$ skips entire groups.
\end{proof}

\subsection{Monotone approximation within blocks}

The following argument will also allow the target lengths to jump
upwards at the boundary of a block. Suppose the lengths $\psi(n)$
are nonincreasing separately on each $\cD_N$, with $\Psi(X)\to\infty$,
and satisfy, for all sufficiently large $J$,
\begin{equation}\label{eq:budget}
 \sum_{j=0}^J 2^j\psi(2^j)\le C_\psi\big(1+\Psi(2^J-1)\big).
\end{equation}
For globally nonincreasing lengths this holds since, for $j\ge1$,
\[
 2^j\psi(2^j)\le2\sum_{2^{j-1}\le n<2^j}\psi(n).
\]
In particular it suffices to establish the theorem under
\eqref{eq:budget}. All arcs within a block are translates by
$-\theta_j$ of $J(\psi(n))$, and are nested there.

Fix $L=2^\ell$. Divide every block $N=2^j\ge L$ into $L$ equal
subintervals of length $N/L$. On each subinterval bound the target
from above by the arc at its first integer and from below by the arc
at its last integer. The differences of the lengths over the $L$
subintervals sum to at most $\psi(N)$ by monotonicity within the
block. Thus the total difference of the expectations of the two
approximating counts in that block is at most $N\psi(N)/L$.

For each of the $L$ relative positions, both sequences of arcs are
covered by Proposition~\ref{prop:block}, with
$a=1+r/L$, $b=1+(r+1)/L$, $0\le r<L$. The endpoints are integers
after multiplication by $N$, so each corresponding expectation is
exactly the length of the arc times $N/L$. Call $X$ a boundary
if $X$ is the last integer of a subinterval. For a count through
such a boundary, each position uses a prefix of
its own sequence of blocks. All of these prefixes end either just
before or just after the last block under consideration.
If the cumulative expectation at a position diverges, its error is
little-oh of that expectation almost everywhere. If it is bounded,
the error is bounded almost everywhere. The sum of the upper
expectations through a boundary $X$ is at most
\[
 \Psi(X)+\frac1L\sum_{2^j\le X}2^j\psi(2^j)+O_L(1)
 \le \Psi(X)+\frac{C_\psi}{L}(1+\Psi(X))+O_L(1).
\]
Here and below the finitely many blocks with $N<L$ are absorbed
in $O_L(1)$. It follows that the errors for all $L$ positions
together are $o_L(\Psi(X))$ for fixed $L$ and almost every $t$.
The difference of the upper and lower expectations is at most
$C_\psi(1+\Psi(X))/L+O_L(1)$.

For a cutoff $X$ inside a subinterval, use the two adjacent
subdivision boundaries and monotonicity of the original count.
Their expectations differ by at most $N\psi(N)/L$, which is
$\le C_\psi(1+\Psi(X))/L$ by \eqref{eq:budget}. In particular
the expectation at the later boundary is $O_\psi(1+\Psi(X))$,
so the endpoint errors are still $o_L(\Psi(X))$.
The upper limit of the absolute relative error for the original
count is therefore $O_\psi(1/L)$. Intersect the full measure sets
for all powers of two $L$ and let $L\to\infty$. This proves
\eqref{eq:target}.

Reflection gives the positive sign of the drift by applying the proof
to $-\alpha$ and reflecting the arcs and shifts. Indeed, the proof
only uses nesting within each block and the specified lengths.
Changing any choice of open or closed endpoints affects at most
a countable set of $t$. This completes the proof of
Theorem~\ref{thm:target}.

\section{Consequences and scope}\label{sec:scope}

\subsection{An arbitrary selection of scales}

Let $0\le a_j\le1$ be prescribed, put $A_J=\sum_{j<J}a_j$ and
let $\theta_j$ be arbitrary fixed shifts. With $x_n$ as in
\eqref{eq:sequence}, put $w_n=\beta\log(1+1/n)$.
If $A_J\to\infty$, then for any $\beta>0$, any irrational $\alpha$,
and almost every $t$,
\begin{equation}\label{eq:loglaw}
 \#\big\{1\le n<2^J:\ \{x_n+t+\theta_{j(n)}\}<a_{j(n)}w_n\big\}
       \sim\beta(\log 2) A_J .
\end{equation}
Here $\{x\}$ denotes the fractional part. We may cap lengths at one
in the finitely many initial blocks where necessary. In each
subsequent block the expectation telescopes to $a_j\beta\log 2$,
and $2^j\psi(2^j)\le\beta a_j$. Thus \eqref{eq:budget} holds,
since $a_J\le1$. If $\sum_j a_j<\infty$, there are only finitely
many hits almost everywhere. In particular the divergent assertion
holds on any predetermined infinite subsequence of dyadic blocks,
by taking $a_j$ to be its indicator. The choice $a_j=1/(j+1)$ gives
a main term asymptotic to $\beta(\log 2)\log J$.

For $\alpha=\log_{10}2$ and $\beta=1/\log 10$, the lengths $w_n$
give another interpretation. Here $\alpha$ is irrational since
$2^b=10^a$ is impossible for positive integers $a,b$. The
condition
\[
 \{n\alpha-\beta\log n+t\}<\beta\log(1+1/n)
\]
is equivalent to $n\le 2^n10^{t-m}<n+1$ for some integer $m$.
Theorem~\ref{thm:target} gives a count asymptotic to $\log_{10}X$
up to $X$ for almost every $t$. The specific phase $t=0$
asks whether the decimal expansion of $2^n$ begins with the digits
of $n$, as in Fang \cite{Fang}. Indeed $m\ge0$ in this case since
$2^n\ge n+1$. The almost everywhere conclusion
leaves this prescribed phase undecided.

\subsection{A common cause for two different limits}

For example, take the continued fraction with $L_-=\infty$ constructed
in the introduction. For each $s>0$ the function $R_N(s)$ returns
to $2s$ along the convergent squares and has arbitrarily large
peaks. Nevertheless \eqref{eq:loglaw} holds even if the selected
blocks are confined to scales chosen from the lower convergents
producing these peaks. To make this explicit, put
$T_i=\beta/(\alpha-p_i/q_i)$ on a subsequence of lower convergents
with $(\log q_{i+1})/q_i\to\infty$. Select the blocks containing
$T_i$, discarding repetitions. There are infinitely many since
$T_i\to\infty$. For $a_j$ the indicator of those blocks,
\eqref{eq:loglaw} counts hits there with asymptotic mean
$\beta\log 2$ per selected block, for almost every translate.

The distinction can be read directly from the estimates.
When the stationary point lies well inside the observation window,
\eqref{eq:root} gives $\asymp_s N/d$ pairs near it for each eligible
multiple $d$ of $q$. Each such separation contributes $\asymp_s 1/d$
after normalization. The sum in \eqref{eq:harmonic} can be large. In a translated
one-point count, the expected cost of removing the same neighborhood is
linear in its relative length, as in \eqref{eq:remove}. The uniform
bound \eqref{eq:uniform} then controls the remaining effect of the
rational rotation on the low frequencies.

\phantomsection

\end{document}